\documentclass[11pt]{article}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype,booktabs,tikz}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}

\author{Obinna Okechukwu}
\date{}

\hypersetup{pdfauthor={Obinna Okechukwu},pdftitle={Sharpness of the Peres\textendash Schlag bound for lacunary sequences}}
\title{Sharpness of the Peres--Schlag bound for lacunary sequences}
\begin{document}
\maketitle
\begin{abstract}
Peres and Schlag (2007, published 2010) proved that for every increasing sequence of positive integers $(n_j)$ with at most $m\ge2$ terms in each interval $[u,2u]$, there exists a real $x$ such that $\|n_jx\|\ge c/(m\log m)$ for all $j$, where $\|\cdot\|$ denotes distance to the nearest integer. We prove that this bound is sharp up to an absolute constant. For each $m$ we construct such a sequence for which every real $x$ satisfies $\|n_jx\|\le C/(m\log m)$ for some $j$. Our sequence is a union of at most $m$ sequences with successive ratios greater than three, so each contributes at most one term to a doubling interval. The logarithm comes from a choice of $O(16^k/k)$ words of length $k$ in base sixteen such that every infinite digit string contains one of them starting among its first $k$ positions.
\end{abstract}


\section{Introduction}
How far from the integers can we keep all the multiples $n_jx$
by choosing a single real $x$? Erd\H os \cite[p.~96]{Erdos} asked in 1975 whether
a sequence with successive ratios bounded away from one always
admits an irrational $x$ for which the multiples are not dense
modulo one. As recounted by Peres and Schlag \cite[p.~2]{PS},
Pollington \cite[p.~511]{Pollington} and de Mathan
\cite[p.~237]{Mathan} answered this question affirmatively.
The quantitative problem asks how large an interval about zero
the orbit can miss. Peres and Schlag \cite[Theorem~3.1]{PS} gave a bound in terms of the largest number of
terms in any doubling interval. We construct sequences showing that
even the logarithm in their bound is necessary.

We write $\|y\|$ for distance to the nearest integer and
$\T=\R/\Z$. For an integer $m\ge2$, consider the increasing sequences
$S=(n_j)_{j\ge1}$ of distinct positive integers for which
\begin{equation}\label{doubling}
 n_{j+m}>2n_j\qquad(j\ge1).
\end{equation}
Thus each closed interval $[u,2u]$, $u>0$, contains at most $m$ terms.
Equivalently, $S$ is the union of at most $m$ sequences with successive
ratios greater than two. Indeed, the indices in each residue class
modulo $m$ give one such sequence. Conversely, each such sequence contributes at most one term
to a doubling interval.

The guaranteed distance is
\[
 \Delta_m=\inf_{S}\ \sup_{x\in\T}\ \inf_{n\in S}\|nx\|.
\]
Peres and Schlag \cite[Theorem 3.1]{PS} proved the
lower bound below for $m\ge4$, which gives the cases $m=2,3$
by inclusion. Rosenfeld and Shen \cite[Theorems~1, 8 and~10]{RS}
use a weighted binary tree to obtain $1/(64m\log_2 m)$ for $m\ge2$
under the weaker cap of $m$ terms in each $(2^j,2^{j+1}]$.
Their result also gives computable rotations for computable sets,
following the effective consecutive-ratio result of Mourad
\cite[Theorem~5.13]{Mourad}.
We prove the matching upper bound for the doubling condition in a form
that also controls the distance to every point of the orbit
$\Z x=\{jx:j\in\Z\}$. We use natural logarithms unless indicated.
\begin{theorem}\label{main}
There are absolute constants $c,C>0$ such that
\[
 \frac{c}{m\log m}\le\Delta_m\le\frac{C}{m\log m}.
\]
For each $m\ge2$ there exist infinite sequences $S_1,\dots,S_b$,
$b\le m$, each with successive ratios greater than three, such that
for every $x\in\T$ there is a $j$ with
\[
 \sup_{z\in\Z x}\ \inf_{n\in S_j}\|nx-z\|\le\frac{C}{m\log m}.
\]
\end{theorem}

For irrational $x$, the orbit $\Z x$ is dense. Thus one of our
sequences comes within $C/(m\log m)$ of every point of the circle.
Weyl's metric theorem already gives uniform distribution for
almost every $x$ along any fixed sequence of distinct integers
\cite[\S2]{ABT}. For lacunary sequences, Peres and Yang \cite[Theorem~1.1]{PY} show that for
a fixed lacunary sequence the largest gap among its first $N$
multiples modulo one has order $(\log N)/N$ for almost every $x$.
Here we must account for every $x$, and the choice of sequence
may depend on it.

Including $1,\ldots,m$ and continuing with sufficiently large gaps gives
an upper bound $1/(m+1)$ by considering the shortest circular gap among
$0,x,\dots,mx$. To gain a logarithm we use blocks of $k$ consecutive
powers of a fixed base $M$. Of the $M^k$ digit strings of length $k$,
we need only about $M^k/k$ to ensure that one of the $k$ shifts
of any expansion starts with a selected string. We can then afford one
sequence for each selected string. To see the difficulty, suppose
each sequence misses a different arc. We must arrange the blocks so
that whichever string occurs, its sequence hits its own missing arc.
A second base expansion will encode all the offsets at once.
For instance, if $w=0.ab$ in base $L$, the first digits of
$w$ and $Lw$ modulo one are $a$ and $b$, respectively. Thus
one approximation to $w$ prescribes two offsets. For the optimal
error in simultaneous interpolation by powers of $L$, see Hare
and Ramsey \cite[Theorem~5]{HR}.

\section{A family of words met by every expansion}
We select a word when a lowest-ranked window occurs at either
end, allowing a tie if an endpoint attains the minimum. This is
the closed syncmer rule of Edgar \cite[Figure~1]{Edgar}.
Mar\c cais, DeBlasio and Kingsford \cite[Lemma~1]{MDK} relate
universal hitting sets to minimizer density. For the random-order
calculation with repeated windows see \cite[\S2.3]{ZKM}.
Here we need a count of distinct words and a guarantee for every
expansion, including periodic ones.

\begin{lemma}\label{mark}
Fix $M=16$. For all sufficiently large integers $k$, there is a choice of at
most $5M^k/k$ marked half-open intervals
$[uM^{-k},(u+1)M^{-k})$, $0\le u<M^k$, so that for each $y\in\T$
one of $M^iy$, $0\le i<k$, lies in a marked interval.
\end{lemma}
\begin{proof}
Let $d=\lceil4\log_M k\rceil$ and $r=k-d$. This leaves nearly $k$ starts
while $M^{-d}\le k^{-4}$ makes the total cost of repeated pairs
$O(k^{-2})$. Give the words of length
$d$ a total order. A word of length $k$ contains $r+1$ windows of length
$d$, indexed by their starting positions $0,\ldots,r$. Mark the word
if a least window occurs at position $0$ or $r$. A repeated
minimum qualifies whenever one occurrence is at an end, since
periodic expansions may have no unique minimum.

In an infinite string choose a least window among starts
$0,\ldots,2r$. If its start $i$ is at most $r$, it is least in the
word beginning at $i$. Otherwise it is least in the word beginning at
$i-r$, where it occupies the last position. In either case the chosen
word starts at or before $r$. Figure~\ref{windows} shows the two choices.
At endpoints we use the terminating expansion, for which the
word gives the half-open interval containing the point.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.73cm,y=0.62cm]
\foreach \y/\i/\a/\b in {1/2/2/7,0/8/3/8}{
 \draw[gray] (0,\y)--(10,\y);
 \draw[line width=1pt] (\a,\y)--(\b,\y);
 \foreach \j in {0,...,10} \fill (\j,\y) circle (1.5pt);
 \draw[fill=white,thick] (\i,\y) circle (4pt);
 \node[right] at (10.3,\y) {$i=\i$};
}
\foreach \j/\l in {0/0,5/r,10/2r}\node[below] at (\j,-.15) {$\l$};
\end{tikzpicture}
\caption{Window starts for $r=5$. Each heavy segment contains the
six starts of a single word. A minimum (open circle) can be placed
at its left or right endpoint.}\label{windows}
\end{figure}

Now order the $d$-letter words by a uniform random permutation.
In a uniformly chosen $k$-letter word, two specified windows agree
with probability $M^{-d}$. For overlapping windows at distance $a<d$,
agreement prescribes a period $a$ on $d+a$ letters and leaves exactly
$a$ letters free. Disjoint windows are independent.
If the windows are distinct, the least is equally likely to occupy
any position. Thus the expected marked fraction is at most
\[
 \frac{2}{r+1}+\binom{r+1}{2}M^{-d}\le\frac5k
\]
for large $k$. Some order therefore meets the bound.
\end{proof}
\section{Prescribing all offsets at once}
\begin{proof}[Proof of the upper bound in Theorem~\ref{main}]
For $M=16$ and large $m$ let $k$ be the largest integer with $5M^k/k\le m$.
Then $k$ is comparable to $\log m$ and
\[
 \rho=M^{-k}<\frac{5M}{m(k+1)}.
\]
Indeed the inequality defining $k$ fails at $k+1$.
Let $c_1,\ldots,c_b$ be the midpoints of the marked intervals of
Lemma~\ref{mark}. Choose an integer $L>10/\rho$ and set
$\theta_j=L^{j-1}$. For each $g\ge1$, choose a positive multiple $U_g$ of $g!$
larger than $\theta_b g$ and larger than four times every integer
already used. Append to $S_j$ the block
\begin{equation}\label{block}
 U_g M^i+\theta_j g,\qquad 0\le i<k.
\end{equation}
Within each sequence the ratios in a block exceed $M/2$ and the
ratios between blocks exceed four. The sorted union, with repetitions
removed, therefore satisfies \eqref{doubling}.

For rational $x$, the quantity $U_gx$ is zero modulo one for all
sufficiently large $g$. The first terms of these blocks in $S_1$
then visit the whole finite orbit.

Suppose $x$ is irrational and each $S_j$ misses some point $z_j$ of
the circle by at least $2\rho$. Take $u_j\in[0,1)$ representing
$z_j-c_j$ and put
\[
 w=\sum_{j=1}^b \lfloor Lu_j\rfloor L^{-j}.
\]
The first base-$L$ digit of $\theta_jw$ modulo one is
$\lfloor Lu_j\rfloor$, so $\|\theta_jw-u_j\|\le1/L$.
By density of the positive orbit \cite[Proposition~4.1.1]{HK} choose $g$ with
$\|gx-w\|<\rho/(10L^b)$. Simultaneously for all $j$,
\[
 \|\theta_jgx-u_j\|\le\theta_j\|gx-w\|+1/L<\rho.
\]
Since this approximation holds for every $j$, we may use whichever
interval Lemma~\ref{mark} supplies for $U_gx$. It gives $i$ and $j$
with $\|M^iU_gx-c_j\|\le\rho/2$. The corresponding integer
in \eqref{block} satisfies
\[
 \|(U_gM^i+\theta_jg)x-z_j\|<3\rho/2,
\]
a contradiction. Thus for this $x$ one sequence comes within $2\rho$ of every point.
Taking $z=0$ proves the asserted bound. For the finitely many smaller
$m$, enlarge $C$ so the bound is at least $1/2$ and use the powers of four.
\end{proof}

\section{Consecutive ratios}
How large a distance can one guarantee if $n_{j+1}/n_j\ge1+\varepsilon$
for every $j$? Katznelson \cite[pp.~211--212]{Katz}
connected this question with coloring the integers. If
$\|n_jx\|>\delta$ for all $j$, partition the circle into
$\lceil1/\delta\rceil$ equal arcs and color $a$ by the arc containing
$ax$. Integers at distance $n_j$ then have different colors.
A bound for this particular coloring procedure need not be sharp
for the chromatic number.

For the history of the estimates, see Peres and Schlag
\cite[p.~2]{PS} and Rosenfeld and Shen \cite[\S9.1]{RS}.
Katznelson obtained a lower bound of order
$\varepsilon^2/|\log\varepsilon|$ and Akhunzhanov and Moshchevitin
removed the logarithmic loss in that estimate.
Taking $m$ just above $\log 2/\log(1+\varepsilon)$
in \eqref{doubling} gives a lower bound of order
$\varepsilon/\log(1/\varepsilon)$ as $\varepsilon\downarrow0$.
Our example allows $U_g+g$ and $U_g+Lg$ in different sequences.
Their ratio tends to one, so the example leaves the sharpness of
this last bound undecided.

One can also allow several multipliers. For $M\ge8$, $n_1\ge2$
and successive ratios at least $1+1/M$, Moshchevitin
\cite[Theorem~1]{Mos} finds $d$ multipliers $x_1,\ldots,x_d$ with
$\max_i\|n_jx_i\|\ge 2^{-11}(M\log M)^{-1/d}$ for every $j$.
The multiplier in this estimate can vary with $j$ within one fixed list.

\section*{AI assistance}
Several AI models were used in exploring constructions, checking finite cases, and assisting with proof development. The author has verified the results and takes responsibility for them.

\end{document}